\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\ext}{\operatorname{ext}}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\lin}{\operatorname{span}}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Pure-State Incomparability and Local Tomography},pdfsubject={QR25 v3. Exchange and postselected right operations},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Pure-State Incomparability and Local Tomography}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Two laboratories each see a prescribed pure state. Can one laboratory convert one joint pure preparation into another, in whichever direction is easier? We allow arbitrarily rare success and approximation. In finite-dimensional causal theories admitting a continuous physical exchange and local tomography on a pair, comparability on a restricted set of states is equivalent to local tomography on all powers. If the first failure occurs on $k$ sites, we find arbitrarily close pure states on $2k-2$ sites that resist conversion in both directions. Two fixed binary tests certify linear lower bounds on both sides of the origin along an exchange curve. For one fixed measurement on one copy, three outcomes are necessary and sufficient to certify both directions uniformly near zero. The proof tracks the spans of two families of conditional operations, then extracts a compact group orbit by maximizing a determinant. A separate comparison from a pure component of weight greater than one half can replace pair tomography. This threshold is sharp for the restricted test. A collective Pauli symmetry gives exact purification and reversible comparison on every equal double while retaining hidden information on a pair.
\end{abstract}


\section{Introduction}

Consider a pure state shared by two laboratories. Each laboratory, in isolation, sees the same prescribed pure state. In ordinary quantum theory the joint preparation is determined. In a general operational theory even all the statistics of separate measurements may leave the joint state undetermined. Can this ambiguity persist if, given two such joint states, the laboratory on the right can turn one into the other?

We allow the laboratory to choose the easier direction for each pair, announce success with arbitrarily small positive probability and approximate the target on the successful trials. It need never produce a purification of an arbitrary mixed state. We study the reachability relation on pure states. In the setting below any first failure of local tomography beyond a pair forces two states that are incomparable, even after taking closures.

The distinction between the two directions matters. For example, on a line segment take the semigroup consisting of the identity and a constant preparation of one endpoint. The endpoints are comparable, yet the only conversion between distinct endpoints is irreversible. In our problem the obstruction comes from a physical exchange that carries correlations with spectators. We place no upper bound on its length.

\paragraph{Relation to purification.}
Chiribella, D'Ariano and Perinotti \cite{cdp} study existence and reversible uniqueness of purifications. Nakahira \cite{nakahira} combines purification with local equivalence of processes and discusses a version using an equivalent purifying system. Here the allowed operation may depend on both states and need not be reversible. We ask how far this comparison can be weakened when the goal is local tomography. Only the separate reconstruction corollary invokes ordinary channels for every ordered pair \cite{qr01}.

\paragraph{Why the pair needs its own hypothesis.}
Purification without local tomography is known, for example in doubled quantum theory \cite[Appendix D]{doubled}. Bilocal classical theory \cite[Postulates 2--3 and Property 8]{bct} already has a half-and-half split of pure products with locally interchangeable labels. Its finite simplices have discrete automorphism groups. Doubled quantum theory has two single-site sectors. Its pair table cone is the direct sum of the four positive matrix cones indexed by the two local sector labels, since taking diagonal sector blocks yields the table and arbitrary positive diagonal blocks are allowed. A connected path of table automorphisms must preserve each summand, as the normalized extreme rays in each form a separate connected component. A flip exchanges two components. Thus neither example supplies the exchange of Section~\ref{sec:test}. We give examples satisfying that exchange, using fermionic degrees \cite{fermion40,qr24} and the collective symmetry construction of \cite{twirl}. In the latter example equal-double uniqueness holds but uniqueness on a larger auxiliary fails explicitly.

\paragraph{What changes when the direction can vary?}
Theorems~69.9 and~69.27 of \cite{unified} give a directed obstruction and a directed infinitesimal test under pair tomography. Lemmas~69.10, 69.11 and 69.28 there supply the translation argument, restoration of marginals and a maximal-rank construction under orbit inclusions. With variable directions those inclusions are unavailable. Section~\ref{sec:group} tracks both ranks simultaneously. The proof maximizes a determinant to remove the sign ambiguity in each tangent step. It shows that an infinitesimal comparison test for one family alone forces the group generated by the flows to be abelian. Determinant maxima have been used for normalized cone automorphisms \cite[Proposition 52]{nakahira} and bipartite records \cite{qr18}. Here the determinant is that of a moving basis of a reachable span. It is optimized on a compact orbit that may include limits of pure points.

The exchange has no length bound. We rederive the finite representation input of \cite{qr24} in Appendix~\ref{sec:appendix} and use only one fresh site in Section~\ref{sec:reduce}. The comparison theorem and its two fixed witnesses are independent of the ordinary purification reconstruction theorem used in Corollary~\ref{co:reconstruction}.

\section{The comparison experiment}\label{sec:test}

\subsection{Operational assumptions}
Each system has a closed pointed generating cone in a finite-dimensional real vector space and a unique deterministic effect $u$ strictly positive on nonzero positive vectors. Its normalized base is compact. All normalized states can be prepared, and physical binary outcomes separate states. A pure state is an extreme point of the base. An event is a branch of a finite physical test. It acts linearly and positively in the presence of any spectator, and its output mass is its probability. A test sums to a mass-preserving channel on all extensions. Effects are destructive events and $u$ discards. We use the trivial system, bilinear sequential and independent composition, interchange for disjoint operations, structural permutations, classical randomization with arbitrary probabilities, conditioning and coarse graining. Discards and probabilities multiply on independent experiments. Relabelling is natural for placements. An event includes its actions beside spectators.

Write $A$ for a site, $V_j$ for the space on $A^j$, $\Omega_j$ for its base and $d_j=\dim V_j$. Put $V=V_1$ and $m=d_1>1$. Use $\boxtimes$ for independent preparation, bilinear on state spans. In vector spaces we use the ordinary tensor product. Independent preparation and product measurements give maps
\begin{equation}\label{eq:table}
 i_j: V^{\otimes j}\longrightarrow V_j,\qquad
 \pi_j:V_j\longrightarrow V^{\otimes j},\qquad \pi_j i_j=I .
\end{equation}
Indeed physical effects span the dual by separation and the unit. A product probability depends only on the row of each effect on its own system, by conditioning on all other outcomes first. The same argument works for two blocks of arbitrary sizes. We call $\pi_j z$ the table of $z$.

Local tomography on the powers means $d_j=m^j$ for every $j$. If every system has a complement making it reversibly equivalent together with that complement to a power of $A$, this gives local tomography on arbitrary composites. Insert fixed states of the complements, absorb them into local tests on the enlarged blocks and finally use discard to recover the original states. The converse follows by iteration.

\paragraph{Exchange through $N$ sites.}
A family of physical two-site channels has placements $P_j(s)$, $2\le j\le N$, continuous on the full spans for $0\le s\le1$. Each starts at identity and ends at the structural transposition of the active sites. Each $P_N(s)$ maps $\Omega_N$ onto itself. This implies invertibility on its span. The affine automorphism group of a compact convex body is compact on its affine hull, by bounding maps and inverses on an affine basis. Thus the inverse is a limit of positive powers. Independent insertion intertwines the smaller placements with this one and gives simultaneous inverse limits there. We require
\begin{equation}\label{eq:aut}
                \pi_2 P_2(s)=B(s)\pi_2 .
\end{equation}
This says that equal pair tables remain equal during the exchange. It is automatic when $d_2=m^2$. The path can depend on $N$. We assume such exchanges through unbounded widths unless a finite cutoff is specified.

\subsection{Tests on two equal halves}

Fix any pure $p\in\Omega_1$. Set
\[
 o_j=p^{\boxtimes j},\qquad F_j=\{z\in\Omega_j:z_i=p\text{ for every site }i\}.
\]
These are compact faces by purity of $p$. All their points have table $p^{\otimes j}$. In fact conditioning on an outcome at one site leaves every other pure marginal fixed in every nonzero branch, by extremality and discard. Iterate this observation. Thus $F_j=\{o_j\}$ whenever $d_j=m^j$, and then $o_j$ is pure.

For $X=A^n$ and $x\in\Omega_{2n}$ let $\mathcal R_n(x)$ be the closure of all normalized successful outputs
\begin{equation}\label{eq:reach}
 \frac{(I_X\boxtimes T)x}{u_{2n}((I_X\boxtimes T)x)},\qquad T:X\longrightarrow X ,
\end{equation}
over actual events with positive denominator. The numerator uses the placed event. There is no lower bound on the denominator. This set is compact convex. Randomize between two tests with weights adjusted for the two success probabilities and merge their success outcomes. Take closure only after normalization.

Use the distance $d(x,y)=\sup_b|b(x)-b(y)|$ over physical binary outcomes on the full register. This gives a norm on differences by separation, finite dimensionality and boundedness of the effect rows. Write
\[
 \epsilon_n(x,y)=\operatorname{dist}(y,\mathcal R_n(x)),\qquad
 a_n(x,y)=\min\{\epsilon_n(x,y),\epsilon_n(y,x)\}.
\]
Thus $a_n=0$ permits either direction, with the acting laboratory always on the right.

\begin{theorem}[Incomparable pure states]\label{th:main}
Assume $d_2=m^2$. The following are equivalent.
\begin{enumerate}
\item Local tomography holds on the powers.
\item For one pure $p$, at each $n\ge2$ for which $o_n$ is pure, every two pure states on $XX$ with both half marginals $o_n$ satisfy $a_n(x,y)=0$.
\item For every pure $p$ and each such $n$, the indicated states coincide.
\end{enumerate}
If $k$ is the first width with $d_k>m^k$, then for every pure $p$ there are two such states at $n=k-1$ with $a_n(x,y)>0$. An exchange through $2k$ sites suffices for this assertion. In particular, an exchange through $2b$ and the tests at $2\le n<b$ imply tomography through $b$ for any $b\ge3$.
\end{theorem}

The two states in the obstruction agree on all separate tests of the halves, even when each laboratory is allowed arbitrary joint measurements within its half. This follows by conditioning and purity of the half marginals. Acting on the right can change its own marginal during the attempted conversion.

\begin{theorem}[Fixed measurements for arbitrarily close states]\label{th:local}
At a first failure $k\ge3$ put $n=k-1$, $F=F_{2n}$ and $J=(1\ \ n+1)$. The exchange through $2k$ induces a continuous path of affine automorphisms of $F$ from identity to $J|_F$ as specified in Lemma~\ref{le:reset}. For \emph{any} $Y\in\operatorname{Lie}(\Aut(F))$ with $\exp Y=J|_F$, there are a point $x$ exposed in $F$, two physical binary outcomes $b_+,b_-$ on the whole double, and $c,t_0>0$ such that, writing $x_t=\exp(tY)x$,
\begin{equation}\label{eq:linear}
 \begin{aligned}
 b_\rho(x_{\rho t})-\max_{z\in\mathcal R_n(x)} b_\rho(z)&\ge ct,\\
 b_{-\rho}(x)-\max_{z\in\mathcal R_n(x_{\rho t})} b_{-\rho}(z)&\ge ct
 \end{aligned}
 \qquad(0<t<t_0,\ \rho=\pm1).
\end{equation}
All points of $F$ have both half marginals $o_n$. In particular $x,x_t$ are pure and $c|t|\le a_n(x,x_t)\le d(x,x_t)=O(|t|)$ for $0<|t|<t_0$.

Among single fixed measurements on one copy, three outcomes are necessary and sufficient to exclude both conversions for all sufficiently small nonzero $t$. Here exclusion means that the target distribution is outside the set of distributions obtained from the corresponding closed reachable set.
\end{theorem}

An exposed point is the unique maximizer of some affine score. We require exposure only in the face. Since $J|_F\in\Aut(F)^0$, such a logarithm exists by the maximal torus theorem for compact connected Lie groups \cite{knapp40}. The chosen logarithm specifies a curve of target preparations and need not be a physically available control. The witness may depend on $p$, the exchange, the width and $Y$. There is no uniform slope assertion. Only one pair across the cut is used to specify the direction. We never require comparison with the image under an interchange of the two entire halves.

\section{From physical events to two commuting families}\label{sec:reduce}

This section separates the representation input from the order argument. A reader interested in the latter can start with Lemma~\ref{le:families}. All closures of rescaled events in this section mean convergence on a finite list of full state spaces, using one nonnegative multiplier for all placements in the list.

\paragraph{Finite representation input.}
For $N\ge4$ we give the input from \cite[Sections 3 and 4.1--4.2]{qr24}. Appendix~\ref{sec:appendix} proves the needed statement directly. Work on the subtheory of powers, retaining all available tests between these types, so every type there has a trivial complement. Take $q=N-1$. For one or two active sites and cutoff $a=q$ or $N$, consider the closure of the rescaled event tuples through $a$. Use its invertible members with inverses in the cone, imposing preservation of $\ker\pi_2$ on the isolated two-site action. The resulting matrix groups project to the single-site action and the pair table action respectively. In the notation of that work, $\mathfrak b=\mathfrak g_q$ is the single-site Lie algebra image. The pair algebra $\mathfrak c$ is generated by the pair image at $N$ and both copies of $\mathfrak b$. We use the following consequences.
\begin{enumerate}
\item The derived algebra $\mathfrak s=[\mathfrak b,\mathfrak b]$ acts absolutely irreducibly on $V$. Its local copies admit commuting lifts through $q$. The pair algebra $\mathfrak c$ lifts through $q$ compatibly with both local copies of $\mathfrak s$. Here a lift is a Lie algebra homomorphism projecting to the specified action. Its exponentials and their inverses are simultaneous limits of rescaled events. The scalar direction lifts to ordinary scalars.
\item The table path $B(s)$ consists of exponential words from $\mathfrak c$. At any width $2\le w\le q$ with one active site fresh, the subspace
\[
                     V_{w-1}\boxtimes V\ \subset V_w
\]
lies in a sum of standard pair modules for the lifted derived algebra of $\mathfrak c$. On that sum the pair action is the given action on $V\otimes V$ times identity on a multiplicity space. The displayed subspace is itself a sum of such copies.
\end{enumerate}
The assertion concerns the lifted action. The physical endpoint need not preserve the independent span. No group section is required. The earlier fibre formula in \cite[Lemma 69.A]{unified} assumed pair tomography. The following proof uses one auxiliary site for both restoration and the whole visible motion.

\begin{lemma}[One fresh site]\label{le:reset}
For $2\le j\le N-2$ there is a real space $M_j$ with
\begin{equation}\label{eq:decomp}
 V_j=V^{\otimes j}\otimes M_j,\qquad
 \pi_j=I\otimes \lambda_j,\qquad
 \dim\operatorname{aff}F_j=\dim M_j-1=\frac{d_j}{m^j}-1
\end{equation}
for a nonzero row $\lambda_j$. Each site admits a positive mass-preserving map in the closure of rescaled local events that restores its marginal to $p$, leaves the complementary marginal unchanged and fixes every state already having marginal $p$ there. The structural swap of any two sites on $F_j$ is joined to identity by affine automorphisms commuting with permutations of all spectator sites.
\end{lemma}
\begin{proof}
Pair a chosen old site with one independently supplied site at width $j+1\le q$. Restrict item 2 to $\mathfrak s$ on the old site. By inserting a fixed normalized fresh state we get a copy of $V_j$ as a submodule. Thus $V_j$ consists of copies of $V$ for that old site. Repeat for each old site at the same cutoff. The local actions commute. Successive evaluation of the intertwiner spaces gives the first equality of \eqref{eq:decomp}, since the commutant on each $V$ consists of real scalars. Conditioning on product rows on the spectators shows that $\pi_j$ intertwines all these actions, first for actual local events and then for the limits and their derivatives. Schur's lemma gives the row $\lambda_j$, nonzero by \eqref{eq:table}. In particular $u_j=u_1^{\otimes j}\otimes\lambda_j$.

Lift a word for the visible flip $B(1)$ at the chosen old and fresh positions. On $V_j\boxtimes V$ it flips exactly those two visible slots. Indeed the coordinates just obtained and those of item 2 intertwine both local $\mathfrak s$ actions, so the change of coordinates acts only on the remaining multiplicity space for these two slots. The lift is positive with positive inverse. It preserves mass on the whole register since discarding the spectators gives the isolated table action and mass is a product row. This discard identity follows by continuity from the event tuples. Insert $p$ on the fresh site, apply the lifted flip and discard the fresh output. The result on $V_j$ is
\begin{equation}\label{eq:reset}
                Q_i=(p u_1)_i\otimes I_{\mathrm{rest}},
\end{equation}
where the identity includes $M_j$. Use the same lifted word for every ordered placement $(i,f)$ with fresh site $f$. Insertion and discard give one simultaneous limit of rescaled single-site events through $N-2$. Thus $U_\tau Q_i U_\tau^{-1}=Q_{\tau(i)}$ for the action $U_\tau$ of any permutation of the old sites. The complementary marginal is preserved by locality and the isolated mass identity. Equivalently, test the complement first and use the isolated map on its conditional input.

Suppose now that $z_i=p$. After the lifted flip the joint output lies in the independent span $V_j\boxtimes V$, and its fresh marginal is pure $p$. Every outcome on the old block gives a multiple of $p$ on that site. Block product rows separate this particular span, hence the joint output equals $(Q_i z)\boxtimes p$. Applying the inverse flip restores $z\boxtimes p$. Since $Q_i z$ already has visible slot $p$ in \eqref{eq:reset}, that inverse leaves $(Q_i z)\boxtimes p$ fixed. This proves $Q_i z=z$ without any hypothesis about purity of joint products.

The product of all $Q_i$ has rank $\dim M_j$ and maps the normalized base onto $F_j$. The base spans, so the image face spans that rank in homogeneous coordinates. This proves the affine dimension formula.

We can also realize the visible path on any two old sites $a,b$ without classifying the pair representation on the full $V_j$. Use the same fresh site $f$. On $V_j\boxtimes V_f$ the lifted flip $W_{af}$ and the lift $\widehat B_{fb}(s)$ of a word for $B(s)$ act on precisely their indicated visible slots, by the same intertwiner argument. Use the ordered pair $(f,b)$ in the middle. Therefore
\[
       W_{af}\,\widehat B_{fb}(s)\,W_{af}
               =B_{ab}(s)\otimes I_{\mathrm{rest}}
           \quad\text{on } V_j\boxtimes V_f .
\]
In particular the fresh slot is unchanged. Insert $p$ and discard $f$ to obtain a map $\widetilde B_{ab}(s)$ on $V_j$. Doing the same with the inverse word gives its positive inverse. All three operations on the larger register are limits of rescaled events acting within $a,b,f$, and commute with permutations of the other sites. The resulting map on $V_j$ is continuous by its visible formula, regardless of the choice of words.

Now $\widetilde B_{ab}(s)^{-1}P_j(s)$ is positive with positive inverse, with $P_j(s)$ placed on $a,b$. Its table action is identity by conditioning first on spectator rows. It preserves mass and $F_j$. On this face the lifted endpoint flip fixes both visible slots by \eqref{eq:reset}. The residual path consequently ends at the structural swap there, as asserted. The largest width used in the construction is $j+1\le q=N-1$.
\end{proof}

\begin{lemma}[Restored operations]\label{le:families}
Suppose $2n\le N-2$ and $F_n=\{o_n\}$. On $F=F_{2n}$ there are compact convex unital semigroups $H,L$ of affine self-maps, commuting elementwise across the families, with $L=SHS^{-1}$ for the exchange $S$ of the halves. Internal permutations of either half normalize $H$, and left permutations commute with $H$. With $Q_R$ the product of the right resets, for $x,y\in F$ we have
\begin{equation}\label{eq:compress}
 Hx=Q_R\mathcal R_n(x)=\mathcal R_n(x)\cap F,\qquad
 \operatorname{dist}(y,Hx)\le C\epsilon_n(x,y)
\end{equation}
for some finite $C\ge1$.
\end{lemma}
\begin{proof}
Both half marginals on $F$ equal $o_n$, pure as a singleton face. Every right event $T$ therefore has constant probability $c_T=u_n(To_n)$ on $F$. If positive, it leaves the left marginal unchanged after normalization. Use the full linear representatives
\[
                     c_T^{-1} Q_R(I_X\boxtimes T)
\]
and restrict to $F$. They are affine self-maps there. Take the closed convex hull of their finite products and identity. It is a semigroup by bilinearity and compact by boundedness on an affine basis. Use the conjugate construction on the left. All cross factors commute before restriction by interchange followed by simultaneous rescaled limits. Each internal right permutation and its inverse belong to $H$, while left permutations commute with $H$.

By construction $Q_R\mathcal R_n(x)\subseteq Hx$ and $Q_R$ fixes $F$. Conversely, each finite product of representatives is a limit of rescaled right events with limiting mass one on $x$. Their approximants eventually have positive success probability and their normalized outputs converge to the product's value. As $\mathcal R_n(x)\cap F$ is closed convex, $Hx\subseteq\mathcal R_n(x)\cap F$. This proves both equalities. The norm of $Q_R$ on differences, enlarged to at least one, gives the inequality. There is no assertion of a deterministic physical reset.
\end{proof}

\section{A comparison lemma for two commuting semigroups}\label{sec:group}

A short step of a flow may be approximable only in reverse. Even if every adjacent pair can be compared, these operations need not compose to a path from the initial point. We first keep track of two \emph{linear spans}, for which either orientation gives the same infinitesimal constraint. A volume maximum then turns a one-sided infinitesimal map into a group action.

Use homogeneous coordinates on $W=\lin F$, so affine maps of $F$ extend uniquely to linear maps on $W$. Write
\[
 a_E(v,w)=\min\{\operatorname{dist}(w,Ev),\operatorname{dist}(v,Ew)\}
\]
for a compact family $E$ of affine self-maps. We use a Euclidean norm. The vanishing of the lower limit below is invariant under a change of norm.

\begin{proposition}[One family, either orientation and either time sign]\label{pr:order}
Let $F$ be compact convex in finite dimension. Let $H,L$ be compact unital semigroups of affine self-maps, commuting elementwise across the two families. An affine involution $S$ exchanges them by conjugation. Let $K$ be the closed group generated by flows $\exp(tT)$ of affine automorphisms of $F$, with $S\in K$. Suppose that for each generating field $T$ and each exposed point $w$ of $F$,
\begin{equation}\label{eq:inf}
             \liminf_{t\to0,\,t\ne0}|t|^{-1}a_H(w,\exp(tT)w)=0.
\end{equation}
Then $K$ is abelian.
\end{proposition}

A sequence on just one side of zero suffices. Both the time sign and the conversion direction may depend on $T$ and $w$. There is no test for $L$ or for comparison with $Sw$. The generating fields need not be invariant as a family under $S$.

\begin{proof}
The group $K$ is compact and connected. Consider the closed linear subspace
\[
 Z=\{w\in W: abw=baw\ \text{for every }a,b\in K\}.
\]
It is $K$-invariant by conjugation. If $K$ is nonabelian then some extreme point of $F$ lies outside $Z$, since the extreme points span $W$. Suppose this happens.

\paragraph{Step 1. Maximize the sum of two ranks.}
Write
\[
 U_E(w)=\lin(Ew),\qquad R(w)=\dim U_H(w)+\dim U_L(w).
\]
Let $\mathcal M$ consist of the maximizers of $R$ on $\ext F\setminus Z$. A maximum exists since ranks take finitely many values. Also $S\mathcal M=\mathcal M$ since $S$ exchanges the ranks. For $w\in\mathcal M$ set
\[
 M_w=\{z\in\mathcal M: U_H(z)=U_H(w),\ U_L(z)=U_L(w)\},
 \qquad P_w=\overline{M_w}.
\]
Both ranks stay constant among nearby extreme points of $F$. Indeed the complement of $Z$ is open, two nonzero minors persist, and the sum cannot increase. We show for \emph{every} $w\in\mathcal M$ that
\begin{equation}\label{eq:two}
               KP_w=P_w,\qquad S U_H(w)=U_L(w).
\end{equation}

First let $w$ be exposed and $w_s=\exp(sT)w$. These points are exposed and for small $|s|$ still belong to $\mathcal M$. Take a basis $e_i w$ of $U_H(w)$ with $e_i\in H$. The columns of $B_s=(e_i w_s)_i$ remain a basis of $U_H(w_s)$ locally. The corresponding orthogonal projector $\Pi_s$ varies smoothly. At each such $s$, \eqref{eq:inf} gives nonzero $t_j\to0$ and members of $H$ taking $w_s$ within $o(|t_j|)$ of $w_{s+t_j}$ or conversely. Pass to one orientation. Applying the $e_i$ and using closure under multiplication gives, respectively,
\[
        (I-\Pi_s)B_{s+t_j}=o(|t_j|)
             \quad\text{or}\quad (I-\Pi_{s+t_j})B_s=o(|t_j|).
\]
In both cases $\dot\Pi_s B_s=0$ by differentiation of $\Pi_s B_s=B_s$. Thus $\dot\Pi_s=0$ by self-adjointness and differentiation of $\Pi_s^2=\Pi_s$. The span is locally constant.

Consider any finite word $k(\mathbf t)$ in generating flows with independent real times. Near $\mathbf t=0$ all intermediate points and flow segments stay in the same neighborhood of constant ranks among extreme points. The preceding argument along successive segments gives $U_H(k(\mathbf t)w)=U_H(w)$ there. For each $h\in H$, analyticity extends $h k(\mathbf t)w\in U_H(w)$ to all parameters. Taking closures gives $U_H(kw)\subseteq U_H(w)$ for every $k\in K$.

For a general $w\in\mathcal M$, approximate $w$ by exposed points $w_i$. To see density, strictly separate $w$ from the compact convex hull of points of $F$ outside a given open neighborhood by a row $b$. A maximizer $a$ of $b(z)+\delta\|z\|^2$ lies inside for small $\delta>0$, and $b+2\delta\langle a,\cdot\rangle$ exposes $a$ by the quadratic identity. The case of empty complement is immediate. The approximants eventually belong to $\mathcal M$ with the same ranks. Their two subspaces converge to those at $w$ by the persistent bases. Passing to the limit gives the same inclusion for every $k\in K$.

Apply the inclusion at $Sw$ with $SkS^{-1}$ and conjugate back. This gives $U_L(kw)\subseteq U_L(w)$ as well. The two original rank minors evaluated at $kw$ are simultaneously nonzero on a dense set in $K$ by analyticity and connectedness. There $kw\in M_w$ since $kw\notin Z$. Thus $Kw\subseteq P_w$. Applying this to every member of $M_w$ and taking closures proves $KP_w=P_w$. Since both semigroups contain identity,
\[
            Sw\in P_w\subseteq U_H(w)\cap U_L(w).
\]
Conjugation gives $S U_H(w)=\lin(L Sw)\subseteq U_L(w)$, and likewise $S U_L(w)\subseteq U_H(w)$. The involution property proves \eqref{eq:two}.

\paragraph{Step 2. Restrict the right operations.}
Fix $x\in\mathcal M$ and abbreviate $M=M_x$, $P=P_x$, $U=U_L(x)$ and $r=\dim U$. Define
\[
 H_U=\{h|_U:h\in H,\ hU\subseteq U\},\qquad G=(H_U^\times)^0 .
\]
The restrictions form a compact semigroup, and its units are compact by projecting the compact set of inverse pairs. Thus $G$ is a connected compact matrix Lie group. It commutes with $L$ on $U$ because $LU\subseteq U$. We claim $GP=P$.

Take $w\in M$, $g\in G$, first with $gw\notin Z$. In a finite extreme decomposition of $gw$ take a term $a$ of positive weight outside $Z$. A representative $h\in H$ of $g^{-1}$ sends every term to $w$ by extremality. In particular $ha=w$, whence
\begin{equation}\label{eq:twoRanks}
          U_H(w)\subseteq U_H(a),\qquad U_L(w)=h U_L(a).
\end{equation}
The second relation uses cross commutation. Neither rank at $a$ can be smaller than at $w$. Thus $a\in\mathcal M$ with both ranks unchanged and $U_H(a)=U_H(w)$. Apply \eqref{eq:two} at both $a$ and $w$ to get $U_L(a)=U$. In particular $a\in U$ and $h|_U=g^{-1}$ forces $a=gw$. Hence $gw\in M$. For fixed $w$ the $g$ with $gw\notin Z$ are dense since $g\mapsto gw+Z$ in $W/Z$ is analytic on $G$ and nonzero at identity. Closure proves the claim. This argument never assumes that a limit of pure states is pure.

\paragraph{Step 3. A maximum on a compact orbit.}
On $B=\lin P\subseteq U$ take the closed group $Q$ generated by $K|_B$ and $G|_B$. It is connected and compact because both preserve the compact spanning set $P$ in both directions. In particular products and inverses are uniformly bounded on a basis from $P$. Choose $\ell_1,\ldots,\ell_r\in L$ with $\ell_1=I$ so that the columns of
\[
                    F_z=(\ell_1 z,\ldots,\ell_r z)
\]
form a basis of $U$ at $z=x$. This is possible since $x$ is nonzero in homogeneous coordinates. On $Qx$ maximize $f(z)=|\det_U F_z|$ in fixed volume coordinates. At a maximizer $y$ the value is positive. Every $v\in Gy$ is also a maximizer because $g$ commutes with $L$ on $U$ and $|\det_U g|=1$.

Fix such a $v$ and a generating field $T$. Then $Tv\in B$. There is a unique endomorphism $A_v$ of $U$ with $A_v F_v=F_{Tv}$. The first column gives $A_vv=Tv$. Differentiating $\log f(\exp(tT)v)$ at zero gives $\operatorname{tr}A_v=0$. We prove
\begin{equation}\label{eq:tangent}
                A_v\in\operatorname{Lie}G.
\end{equation}

\paragraph{Step 4. The moving basis and the sign.}
Choose exposed $z\in\mathcal M$ tending to $v$ with $\dim U_L(z)=r$. This is possible by first taking points of $M$ tending to $v$, then exposed approximants as in Step 1. The columns of $F_z$ are independent for $z$ close to $v$, so they span $U_L(z)$, which may vary with $z$. By Step 1 the flow through $z$ stays in $U_L(z)$. Write
\[
        F_{Tz}=F_z C_z .
\]
Then $C_z$ converges to $C_v$ defined by the same equation at $v$, by the continuous left inverse $(F_z^* F_z)^{-1}F_z^*$ of a full column frame. In particular $F_v C_v=A_v F_v$.

Fix $z$. By \eqref{eq:inf}, passing to a subsequence gives times $\rho t_j$ with $t_j\downarrow0$, $\rho\in\{1,-1\}$ fixed, and maps $h_j\in H$ giving errors $o(t_j)$ in one orientation. Put $\sigma=\rho$ for forward conversion and $\sigma=-\rho$ for reverse conversion. Then
\begin{equation}\label{eq:small}
        h_j F_z=F_z(I+\sigma t_j C_z)+o(t_j).
\end{equation}
Indeed $F_{\exp(\rho t_jT)z}=F_z(I+\rho t_j C_z+O(t_j^2))$ in the fixed space $U_L(z)$. By commutation with each $\ell_i$, forward conversion takes $F_z$ to this frame up to $o(t_j)$. Reverse conversion takes this frame to $F_z+o(t_j)$. Inverting the change of basis on the right gives the opposite sign.

There is no reason for $h_j$ to preserve $U_L(z)$. Instead take $s\ge0$, $b_j=\lfloor s/t_j\rfloor$ and $E_j=I+\sigma t_j C_z$. In the ambient space,
\[
 h_j^{b_j} F_z-F_z E_j^{b_j}
 =\sum_{a=0}^{b_j-1}h_j^{b_j-1-a}(h_j F_z-F_z E_j)E_j^a .
\]
This is $o(1)$ since the left powers are bounded by compactness and $\|E_j^a\|\le\exp(s\|C_z\|)$ for $0\le a\le b_j$. Thus for each $s$ some $h\in H$ satisfies $hF_z=F_z\exp(\sigma s C_z)$. Let $z\to v$ along one sign. Compactness, for each fixed $s$, gives an element of $H$ acting on $F_v$ by $F_v\exp(\sigma s C_v)$. Consequently
\[
                \exp(\sigma s A_v)\in H_U\quad(s\ge0).
\]
These exponentials have determinant one. Such a member of a compact matrix semigroup is a unit. Indeed its powers have bounded inverses by the determinant and norm bounds. Close pairs of powers give positive powers tending to identity, hence the inverse lies in the semigroup. The whole one-parameter group now lies in $G$, proving \eqref{eq:tangent} even if $v$ is a mixed limit point.

\paragraph{Step 5. The orbit and the interchange.}
By \eqref{eq:tangent} and $A_vv=Tv$, every generating field is tangent everywhere to the compact smooth orbit $Gy$. Its flow preserves that orbit by uniqueness of solutions, hence $K$ preserves it. Thus $Qx=Qy=Gy$. Evaluation at $y$ identifies this orbit smoothly with $G$. Indeed the stabilizer fixes each $\ell_i y$ by commutation and these vectors span $U$. This use of the orbit requires no invariance of $U$ under $S$.

In these coordinates $G$ acts by left translations. Its conjugate by $S$ acts transitively and commutes with $G$ on the orbit. Indeed, if $h\in H$ represents $g\in G$, then $SgS^{-1}v=ShS^{-1}v$ for $v\in Gy$ because $S^{-1}v\in Gy\subseteq U$. The representative $ShS^{-1}$ belongs to $L$ and commutes with all representatives in $H$. The conjugate action therefore consists of all right translations. The action $s$ of $S$ has the form
\[
           s(ab)=s(b)\varphi(a),\qquad \varphi(a)=s(1)^{-1}s(a).
\]
Thus $\varphi$ is an anti-automorphism homotopic to identity. Indeed $S$ belongs to the connected group $K$ preserving this orbit, and translations in $G$ are homotopic to identity.

For completeness we recall the obstruction from \cite[Lemma 69.10]{unified}. For the negative Killing form $\kappa$ take the bi-invariant three-form with value $\eta(X,Y,Z)=\kappa(X,[Y,Z])$ at identity. Every bi-invariant form is closed, since inversion has opposite parities on it and on its exterior derivative. A bi-invariant exact form vanishes by averaging a primitive on both sides. Automorphisms preserve $\eta$ and inversion negates it, so $\varphi^*\eta=-\eta$. Homotopy gives $\eta=0$. The negative Killing form is positive definite on the derived algebra of a compact Lie algebra. Taking $X=[Y,Z]$ proves that $G$ is abelian.

Average an inner product on $B$ over $Q$. Its restriction to the orbit gives a translation-invariant metric on the torus $G$, lifting to a constant metric on its universal covering vector space. Each member of $Q$ acts by an isometry homotopic to identity. A lift is an affine Euclidean isometry. Its linear part induces the action on the fundamental group and therefore fixes the lattice pointwise. The lattice spans, so this linear part is identity. Thus $Q$ acts by translations. In particular members of $K$ commute on $Qx$, contradicting $x\notin Z$.
\end{proof}

\paragraph{Two hypotheses that cannot simply be dropped.}
On the quaternion unit ball let $K$ consist of the maps $z\mapsto uzv$ for unit quaternions $u,v$. It is compact, connected and nonabelian. Left multiplications alone act transitively on the unit sphere, so with this $H$ the error in \eqref{eq:inf} is zero. Take $L$ to be the right multiplications and $S$ quaternion conjugation. The families commute across sides and $S$ interchanges them, but $S\notin K$ since it reverses orientation. Alternatively, take $L=H$ and $S(z)=jzj$ for a quaternion unit $j$ with $j^2=-1$. This involution belongs to $K$ and normalizes $H$, but cross commutation fails.

\section{Applying the obstruction}\label{sec:apply}

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:local}]
Under tomography the table fixes the state, so every $F_j$ is a singleton. This proves the forward implication and the exact assertion in Theorem~\ref{th:main}. Conversely, let $k\ge3$ be the first failure. Set $N=2k$, $n=k-1$, $F=F_{2n}$. By minimality $F_n=\{o_n\}$. We can use Lemmas~\ref{le:reset} and~\ref{le:families} at this cutoff.

Fix $Y$ as in Theorem~\ref{th:local}. Suppose \eqref{eq:inf} holds with $T=Y$ at every exposed point. For every permutation $U$ internal to the two halves use the generating field $UYU^{-1}$, allowing repetitions. Each satisfies the same test because $U$ normalizes $H$ and preserves exposed points. At time one these flows give all cross transpositions. Thus the closed group they generate contains every permutation, including the exchange $S$ of the halves. Proposition~\ref{pr:order} makes this group abelian. In particular conjugating the first internal transposition by $S$ leaves its action unchanged, giving
\begin{equation}\label{eq:agree}
                  (1\ 2)=(n+1\ \ n+2)\qquad\text{on } F .
\end{equation}

Choose a set of $k$ positions containing $1,n+1,n+2$ and omitting $2$. On it put $z\in F_k$ different from $o_k$, which exists by \eqref{eq:decomp}, and supply independent copies of $p$ elsewhere. Every proper marginal of $z$ is independent by minimality of $k$. The left swap changes the marginal on the chosen positions to $o_k$. The right swap only permutes $z$ on those positions and cannot give $o_k$. This contradicts \eqref{eq:agree}. For $k=3$ the positions are $1,3,4$. The padded state certifies disagreement of the maps. It need not be one of the two pure witnesses.

\paragraph{Two fixed binary outcomes.}
We have therefore found an exposed $x$ for which the lower limit in \eqref{eq:inf} with $T=Y$ is strictly positive. Write $x_t=\exp(tY)x$ and $\xi=Yx$. By Lemma~\ref{le:families}, $H$ is compact and convex. Set
\[
        C_x=\overline{\R_+(Hx-x)},\qquad H_x=\{h\in H:hx=x\}.
\]
On mass-zero differences we use the linear part of an affine map. For each $\rho\in\{+1,-1\}$ we claim
\begin{equation}\label{eq:cones}
                 \{\rho h\xi:h\in H_x\}\cap C_x=\varnothing .
\end{equation}
Otherwise $\rho h\xi=\lim_j\lambda_j(k_jx-x)$ with $h\in H_x$, $\lambda_j\ge0$ and $k_j\in H$. Choose $t_j\downarrow0$ with $t_j\lambda_j\to0$. Applying $(1-t_j\lambda_j)h+t_j\lambda_j k_j\in H$ for large $j$ to $x_{-\rho t_j}$ gives
\[
             x+t_j\{-\rho h\xi+\lambda_j(k_jx-x)\}+o(t_j)
                 =x+o(t_j)
\]
by uniform boundedness. This reverse conversion contradicts the two-sided lower limit.

Separate the compact convex set in \eqref{eq:cones} strictly from the closed convex cone $C_x$. We obtain a row $f_\rho$ nonpositive on $C_x$ with $\rho f_\rho(h\xi)\ge\eta>0$ on $H_x$, taking the smaller margin for the two signs. Add to each row a row $e$ exposing $x$ on $F$. This keeps both bounds since $e(h\xi)=0$ for $h\in H_x$ by the maximum of $e(hx_t)$ at $t=0$. Now $f_\rho(hx)=f_\rho(x)$ only for $h\in H_x$.

For $t>0$ small, $I\in H_x$ gives $f_\rho(x_{\rho t})-\max_{h\in H}f_\rho(hx)\ge\eta t/2$. For the reverse direction, on a neighborhood of $H_x$ in $H$ we have $\rho f_\rho(h\xi)\ge\eta/2$. On its compact complement $f_\rho(hx)$ stays uniformly below $f_\rho(x)$. Since $h x_{-\rho t}=hx-\rho t h\xi+O(t^2)$ uniformly on $H$, we get
\[
            f_\rho(x)-\max_{h\in H} f_\rho(h x_{-\rho t})\ge\eta t/4 .
\]

Extend each affine score to the full normalized affine hull and precompose with $Q_R$. By \eqref{eq:compress} this fixes the target scores and takes the successful outputs into the corresponding $H$ orbits. For a resulting row $\sum_i a_i e_i$ in a basis of physical binary effects, choose $i$ with probability $|a_i|/\sum_j|a_j|$ and use $e_i$ for $a_i>0$, its complement otherwise. The resulting physical outcome is a positive rescaling plus a constant shift. The shifts cancel. Taking the smaller scaled slope yields \eqref{eq:linear} for both time signs, since $f_\rho$ certifies forward conversion error at $\rho t$ and reverse error at $-\rho t$. Identity gives the upper bound $d(x,x_t)=O(|t|)$.

\paragraph{One fixed measurement.}
With equal probabilities choose the test for $b_+$ or $b_-$. Retain their two success labels separately and merge the other labels. This gives one test with three outcomes, with gaps at least $ct/2$ for $0<t<t_0$ and either sign in \eqref{eq:linear}.

Conversely, fix a binary outcome $b$. Both inputs can reach the same state $o_{2n}$ by discarding the right half and preparing $o_n$ there. Randomizing this channel with identity fills the interval from each input's $b$-probability to $b(o_{2n})$. For neither direction to match its target probability, $b(o_{2n})$ would have to lie strictly between $b(x)$ and $b(x_t)$. This is impossible for all sufficiently small $|t|$ by continuity, including when $b(o_{2n})=b(x)$. Matching one probability matches the entire binary distribution.

Finally $x,x_t$ are exposed in $F$ by affine invariance, hence pure in the full base because $F$ is a face. They have the required marginals. This proves the converse and the first-failure assertion. Restricting an exchange through $2b$ to $2k$ for any putative $k\le b$ gives the finite assertion.
\end{proof}

\paragraph{Why the exposing row matters.}
On the unit disk take $H=\operatorname{conv}\{I,-I\}$, $x=(1,0)$ and $x_t=(\cos t,\sin t)$. The vertical coordinate separates $\xi=(0,1)$ from $C_x$, the negative horizontal ray. Yet its value at $x$ is attained on every $Hx_t$ at the origin. Adding the horizontal coordinate gives a score with a strict reverse gap for negative small times. The two scores $z_1\pm z_2$ illustrate the exchange of roles in \eqref{eq:linear}.

\subsection{A single selected source}

A different weakening tests one source against all targets. On four sites we specify how to choose the source. The selection does not involve a conversion probability.

\begin{corollary}\label{co:one}
Keep the assumptions of Theorem~\ref{th:main}. At each tested $n$ choose one pure source $e$ with both half marginals $o_n$. When $n=2$ require $e$ to maximize
\[
                         d(z,(1\ 2)(3\ 4)z)
\]
over states with these marginals. If for one pure $p$ such sources exist and reach every indicated pure target in the sense of \eqref{eq:reach}, local tomography holds. At a first failure with $k=3$ any source moved by $(1\ 2)(3\ 4)$ fails. For $k\ge4$ every source fails.
\end{corollary}
\begin{proof}
Work at the first failure. The maximum is attained at an extreme point by compactness, convexity of the displacement and finite pure decomposition. At $n=2$ it is positive by the padded state above. We give the common group argument, following \cite[Proposition 69.13]{unified} for the larger widths.

Use the convex semigroups of Lemma~\ref{le:families}. If $e$ reaches every extreme point then $He=F$. Choose $h\in H$ with $he=Se$. Then $hLe=LSe=SHe=F$. Thus $h$ is an affine surjection of $F$ and invertible on its affine hull, so $Le=F$ as well.

Let $K=\Aut(F)^0$ and $G=(H^\times)^0$. Evaluation at $e$ is injective on the linear span of $H$, since every linear combination killing $e$ kills $Le$. For $X\in\operatorname{Lie}K$, lift $\exp(tX)e$ uniquely to $h_t\in H$ by this evaluation. Its inverse on its image is linear, so $h_t$ varies smoothly with $h_0=I$. The limits $h_{t/j}^{\,j}\to\exp(t\dot h_0)$ for both signs give a one-parameter group in $G$, with $\dot h_0 e=Xe$. Thus $Ge$ has the same tangent space at $e$ as $Ke$. By translation it is open in $Ke$, and by compactness closed. Hence $Ge=Ke$. The same holds for the left units. Both actions are free and transitive there.

All permutations belong to $K$ by Lemma~\ref{le:reset}. The orbit argument of Step 5 of Proposition~\ref{pr:order}, with $K$ acting on $Ke$ and $G$ acting by left translations, makes $Ke$ a torus on which $K$ acts by translations. It follows that every even permutation fixes $e$, since the permutation action on the orbit factors through an abelian group. This excludes a moved source for $n=2$.

For $n\ge3$ an internal left three-cycle fixes $e$ and commutes with $H$, so fixes $He=F$. Place a nonindependent $k$-site state as above on a set containing just one site of this cycle and all $n$ right sites. The cycle replaces that marginal by $o_k$, a contradiction.
\end{proof}

The four-site argument leaves open the case of one arbitrarily chosen source fixed by the double transposition.

\subsection{Collective operations on repeated inputs}

\begin{corollary}\label{co:many}
For the incomparable pair $x,y$ of Theorem~\ref{th:main} there is $\delta>0$ such that for each $r\ge1$ the smaller of the two conditional conversion errors between $x^{\boxtimes r}$ and $y^{\boxtimes r}$ is at least
\[
                         1-2\exp(-r\delta^2/2).
\]
The operation may be collective on all $r$ right halves. Its success probability need only be positive.
\end{corollary}
\begin{proof}
Use the argument of \cite[Proposition 69.14]{unified} in both directions. Strict separation of $y$ from $\mathcal R_n(x)$ gives a physical binary outcome $b$ with gap $\Delta=b(y)-\max_{\mathcal R_n(x)} b>0$. Indeed a separating row can be positively rescaled and shifted by the unit to such an outcome, using a basis of effects, complements and randomization.

Test $b$ on successive pairs after collective success. Conditional on success and every positive-probability history, the next pair belongs to $\mathcal R_n(x)$. Leave its right input open, prepare the other pairs independently, select the success and earlier outcomes and discard all unused outputs. This defines a one-copy right event, by interchange. Thus each conditional mean is at most $b(y)-\Delta$. Under the target the trials are independent with mean $b(y)$. At threshold $b(y)-\Delta/2$ the two error probabilities are each bounded by $\exp(-r\Delta^2/2)$ by the conditional exponential moment bound for $[0,1]$ variables (each centered factor has conditional moment at most $\exp(s^2/8)$ at parameter $s$). The threshold test gives the stated distance, with the same bound on the closure by continuity. Take the smaller of the two positive gaps. For the family in \eqref{eq:linear}, one may take $\delta=c|t|$ for all $0<|t|<t_0$, using the same two tests. Thus the error tends to one even for $t=t_r\downarrow0$ if $rt_r^2\to\infty$. The repeated states themselves need not be pure.
\end{proof}

\section{A test for the pair itself}\label{sec:pair}

At $k=2$ each half has a single site. There are no two internal transpositions to distinguish. We now drop $d_2=m^2$ and retain the table condition \eqref{eq:aut}.

\begin{theorem}[A majority component]\label{th:pair}
An exchange through four sites suffices for the following equivalence. One has $d_2=m^2$ if and only if, for some pure $p$, there is a decomposition
\begin{equation}\label{eq:major}
      o_2=w e+(1-w)z,\qquad 1/2<w\le1,\quad e\text{ pure},\quad z\in\Omega_2 ,
\end{equation}
such that $\ext F_2\subseteq\mathcal R_1(e)$. If $F_2$ is nonsingleton, any decomposition as in \eqref{eq:major} admits an extreme target whose error after restoration is at least $(2w-1)/w$ on a suitable affine score of range $[0,1]$ on $F_2$.
\end{theorem}
\begin{proof}
If $d_2=m^2$, take $w=1$ and $e=o_2$. Conversely the face property puts $e$ and every other positive-weight term in $F_2$. Apply the restored right operations of Lemma~\ref{le:families} with $n=1$. Each fixes $o_2$, since an independent input stays independent and the right marginal is restored to $p$.

If $F_2$ is nonsingleton, $e$ belongs to its relative boundary. Take a supporting affine score $f$ with $f(e)=\min_{F_2}f=0$ and $\max_{F_2}f=1$. This requires no exposedness of $e$. Choose an extreme maximizer $y$. For every $h\in H$,
\[
               w f(he)\le f(ho_2)=f(o_2)\le1-w .
\]
The last inequality follows from \eqref{eq:major}, including when $w=1$. Thus $f(y)-f(he)\ge(2w-1)/w$. This proves the claim by \eqref{eq:compress}. The score is normalized on the face. Extend $f$ to the normalized affine hull before composing with $Q_R$ and rescale and shift to a physical outcome if desired. This may change the numerical bound. Finally $F_2=\{o_2\}$ implies $d_2=m^2$ by Lemma~\ref{le:reset}.
\end{proof}

In fact the supporting score singles out just one target that cannot be reached. At $w=1/2$, if every extreme target is reachable, the fibre must be centrally symmetric about $o_2$. Indeed $y=he$ gives $2o_2-y=hz\in F_2$, and convexity extends this to every $y\in F_2$. This is a necessary condition at equality.

The singleton implication of the comparison experiment itself needs no exchange. For actual events approaching $y$, all terms of positive weight have the same success probability. The normalized output on $o_2$ tends to $o_2$ since its right marginal agrees with that of the output on $e$. Taking a subsequence gives $o_2=wy+(1-w)z'$ with $z'\in F_2$ if $w<1$, impossible by the same supporting score. For $w=1$ the target must be $o_2$. Exchange is what turns the singleton conclusion into a dimension equality.

\subsection{When the conclusion is the full quantum theory}

There is a direct consequence for reconstruction with ordinary comparison. To state it separately from the order theorem, take the finite-dimensional operational framework of \cite[Section 2]{qr01}, including a perfectly distinguishable pair on some system and operational equality in all circuits. Do not impose its local equivalence postulate. Assume all types are factors of powers in the sense of Section~\ref{sec:test}, exchanges through unbounded widths satisfying \eqref{eq:aut}, and both of the following conditions on every system $X$.
\begin{enumerate}
\item Every state of $X$ has a pure extension to $XZ$ for some possibly state-dependent $Z$.
\item For every ordered pair of pure states on $XX$ with equal first marginal, some channel on the right takes the first to the second exactly.
\end{enumerate}

\begin{corollary}\label{co:reconstruction}
Under these additional assumptions the following are equivalent.
\begin{enumerate}
\item One independent square of a pure site state has a pure component of weight strictly greater than $1/2$.
\item The theory is locally tomographic.
\item On the given system types the theory has a compatible complex quantum representation with all completely positive trace-nonincreasing maps as events and all finite quantum instruments.
\end{enumerate}
\end{corollary}
\begin{proof}
The ordered comparison supplies the conversions in Theorem~\ref{th:pair}, since every pure component of positive weight has left marginal $p$. It also supplies the higher comparisons in Theorem~\ref{th:main}. Thus the first assertion implies the second, including for factors. Local tomography implies that channels agreeing on all isolated state--effect statistics agree with arbitrary spectators. Indeed they agree on independent inputs by interchange, and those inputs span by tomography. This is the local equivalence hypothesis of \cite[Theorem 1]{qr01}. That theorem with the two additional conditions gives the third assertion. In complex quantum theory the independent square is pure, giving the converse.
\end{proof}

The implication from tomography to the representation is entirely the earlier reconstruction theorem. The new pair criterion enters before that implication. In particular the unordered comparisons of Theorem~\ref{th:main} alone do not implement instruments.

\section{Two different obstructions at the pair}\label{sec:examples}

\subsection{Equality at one half}

The strict inequality in Theorem~\ref{th:pair} cannot be relaxed, even if all the higher tests of Theorem~\ref{th:main} are included. We use the $k=2$ example of \cite[Proposition 11]{qr24}. We recall its operational features to make the conversion explicit.

Each site has a visible qubit and two hidden Majorana generators. On $j$ sites use $2j$ Hermitian generators with $\{c_a,c_b\}=2\delta_{ab}I$ on $j$ hidden qubits. Retain visible Hermitian matrices times ordered Hermitian Majorana words of degree divisible by four. States are the normalized positive matrices in this span. Destructive measurements have positive elements there summing to identity. Independent preparations concatenate lists, and permutations relabel the generators with the reordering signs. Allowed gates include visible unitaries and plane rotations of generators. Disjoint retained words commute and degrees add. Contraction against a retained word removes a matching local support and preserves the degree condition. Orthogonal rotations preserve each exterior degree. For clarity, on consecutive blocks a product of retained even words is the ordinary matrix product on separate tensor factors in Jordan--Wigner coordinates. Contraction against an even effect kills the odd--odd part of a word, including its parity string, by parity on the measured block. On the even--even part contraction is ordinary matrix contraction and retains exactly the matching supports. Permutations are implemented by orthogonal rotations since the site block size is even. On ordered words the local rules preserve degree modulo four, hence parity, so disjoint operations commute with the same reordering signs even on supports outside the independent span. This gives the interchange rule of the cited construction. A continuous exchange rotates through $\pi$ in the plane of the two differences of corresponding generators of the active sites, together with a visible partial swap. This respects \eqref{eq:aut}.

On one site the hidden state is maximally mixed. On two sites only the identity and the degree-four word $G=i^6 c_1 c_2 c_3 c_4$ survive. Thus $d_2=32>4^2$. For pure visible $p$, positivity and the pure visible marginals force the visible factor $p^{\otimes2}$. The fibre is precisely the interval with endpoints
\[
                 e_\pm=p^{\otimes2}\otimes(I\pm G)/4,
                 \qquad o_2=(e_++e_-)/2 .
\]
Supply one ancillary site at the right. Rotate the plane of one right generator and one ancillary generator through $\pi$, then discard the ancillary site. In an ordering with those generators $c_3,c_5$, conjugation by $c_3c_5$ negates just those two and fixes every other generator. The added site is maximally mixed in its hidden factor. The operation negates exactly one generator in $G$, interchanging $e_+$ and $e_-$ by a right channel. Hence the pair test at weight one half succeeds. All $o_n$ for $n\ge2$ are mixed by independent padding of this decomposition and recovery by discard. The higher tests are consequently vacuous. This example proves sharpness for the stated restricted criterion.

\subsection{Exact purification and reversible comparison on every double}

The next example shows why Corollary~\ref{co:reconstruction} needs a restriction at the pair even when the two extra assumptions hold on all powers. It is a collective symmetry restriction as in \cite{twirl}. We verify the additional purification and comparison properties explicitly.

\begin{proposition}\label{pr:pauli}
For every $r\ge2$ there is a theory satisfying the exchange conditions at every width with $d_j=r^{2j}4^{j-1}$ for $j\ge1$. Every state of $A^n$ has a pure extension to $A^n A^n$, and any two pure states on this double with equal left marginal are related by a reversible channel on the right. Nevertheless $d_2=4d_1^2$.
\end{proposition}
\begin{proof}
Take as types just the powers, including the trivial system. At each site take a visible $r$-level system and a hidden qubit. On a list of $j$ sites take the density matrices invariant under collective conjugation by hidden $X^{\otimes j}$ and $Z^{\otimes j}$, with $X,Z$ the usual real Pauli matrices. Allow covariant quantum instruments, with each outcome covariant. The conjugations commute even for odd $j$ and form a representation of the same four-element group at every width. They factor across disjoint lists. Thus states, instruments, discard and placements are consistent under composition. Invariant effects separate invariant states. In a hidden Pauli word the sum of its labels in $\mathbb Z_2^2$ must vanish. The last label is fixed by the others, proving the dimension formula.

The table is the visible partial trace in visible coordinates. For the two active sites write $S_v,S_h$ for the visible and hidden swaps. Conjugation by
\[
          \exp(-it S_v/2)\otimes\exp(-it S_h/2),\qquad 0\le t\le\pi ,
\]
is covariant, is reversible beside any spectators, has the structural endpoint and acts on tables by the visible part alone.

On each half let $U$ run over the two collective generators including the visible identity. They are real symmetric involutions. On the double the operators $U\otimes U$ commute. Invariant states are block diagonal on their joint eigenspaces. Their extreme points are rank-one projectors onto joint eigenvectors, with no restriction to a particular sign sector. Write a unit vector as $\sum_{i,j}A_{ij}|i\rangle|j\rangle$. Its left marginal is $AA^\dagger$, and the eigenvector conditions are
\[
                         U A U=\epsilon_U A,\qquad \epsilon_U\in\{1,-1\}.
\]
Every invariant density matrix $\rho$ has the purification $A=\sqrt{\rho}$ in the positive sector.

Let $AA^\dagger=BB^\dagger=\rho$. Choose a Pauli matrix $P$ on one hidden qubit of the right half, possibly identity, so that $AP$ and $B$ have the same two signs. All four sign pairs occur under conjugation. Choose another Pauli $R$ with that common sign pair. Then $APR$ and $BR$ both belong to the joint commutant and $(APR)(APR)^\dagger=(BR)(BR)^\dagger$. In a finite-dimensional matrix $*$-algebra two such elements differ by a right unitary in the algebra. Indeed decompose it into full matrix blocks with identity multiplicities and extend each polar partial isometry to a unitary in its square block. Thus $BR=APR W_0$ with a unitary $W_0$ commuting with both $U$. Consequently
\[
                        B=APW,\qquad W=R W_0R^\dagger
\]
with $W$ also in the commutant. The required right unitary is $(PW)^{\mathsf T}$. It commutes up to signs with each real symmetric $U$, so its conjugation and inverse are covariant. This proof applies also to singular marginals. Odd $n$ causes no obstruction. The two generators on one half then anticommute, but their conjugations and their doubled operators commute.
\end{proof}

On a pair with fixed pure visible marginals, the hidden joint eigenvectors are the four Bell vectors. The independent input has weight $1/4$ on each. The preceding proposition does not establish a sharp weight threshold under full equal-double purification. It shows that the comparison principle, even with exact existence and reversible uniqueness on equal doubles, cannot by itself supply the pair premise.

\paragraph{Why the size of the purifying system matters.}
In this same theory consider one site against two and suppress a common pure visible product. Write $\Phi$ for a Bell projector. The hidden states
\[
                 \rho=(I_1/2)\otimes\Phi_{23},\qquad
                 \sigma=\Phi_{12}\otimes(I_3/2)
\]
are both pure in the restricted theory. In any decomposition, positivity confines every term to the same support. The two collective generators on that support act as $X,Z$ up to signs, with scalar commutant. The invariant normalized state on it is unique. The site-one marginals coincide. Yet every right success on $\rho$ remains independent across $1\,|\,23$ with hidden site one maximally mixed. The invariant test $\Phi_{12}\otimes I_3$ has probability $1/4$ on all these outputs and one on $\sigma$. This gives a conditional error of at least $3/4$ and separates equal-double comparison from uniqueness on arbitrary common auxiliaries.

\section{Discussion}

A first failure beyond the pair is witnessed by nearby pure states. Two fixed binary tests exchange roles when the time sign changes. A single three-outcome measurement is optimal for certification on one copy uniformly near zero. This count imposes no restriction on measurements chosen anew for each pair. The slope can depend on the model. It remains open here whether a quantitative regularity hypothesis yields a uniform slope or reduces the required exchange width. The single-source question on four sites remains open for a source fixed by the double transposition. At the pair the strict half threshold concerns the restricted comparison test. Its optimal replacement under all the assumptions of Corollary~\ref{co:reconstruction} is not determined.

\paragraph{Reproducibility.}
The script checks finite instances of the Pauli dimension count, exchange with spectators, singular purifications from both the commutant and direct sector projection, the three-site Bell witness, the Majorana flip with odd support on the active site, padded permutation witnesses, and the lifted flip with a spectator. It also checks quaternion examples for the group hypotheses and a disk example for both time signs and the measurement count. The tests do not certify the general representation or orbit arguments.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical development, drafting, literature searches, numerical checks, simulated anonymous criticism, revision and \LaTeX{} preparation.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\appendix
\section{The representation with a fresh site}\label{sec:appendix}

We prove the two input statements in Section~\ref{sec:reduce}. This is a shortened derivation of the part of \cite[Lemmas 4--6, Proposition 7 and Lemma 8]{qr24} used here. We work directly with the real structure of the pair table. Neither a classification of site cones nor a length estimate is needed. We use the standard structure theory of matrix Lie groups, semisimple algebras and highest weights \cite{knapp40,fh15}.

\paragraph{Tuples and slices.}
For $b=1,2$ take all placements of a single event $A^b\to A^b$ on $b\le w\le a$ sites, with a common multiplier. The closure of these rescaled tuples is multiplicative and convex by composition and randomized coarse graining. Its units, with the additional kernel condition of Section~\ref{sec:reduce} for $b=2$, form a group closed relative to the product of general linear groups. Indeed products and inverses pass to the limit within this ambient group, and kernel preservation is a closed condition there. Take the image of its Lie algebra on the site or pair table and denote these images by $\mathfrak g_a,\mathfrak l_a$, respectively. Both contain scalars. The group projection kernels are compact. Indeed for a two-site tuple $T$ with table action $B_T$ and spectator discard $\Delta$, mass on a placement at width $w$ is
\[
       u_w T_w=u_2 T_2\Delta=(u_1\otimes u_1)B_T\pi_2\Delta .
\]
The first equality passes from events to limits and the second only requires the limiting action to preserve the kernel. Thus kernel elements and their inverses preserve the compact spanning bases. The one-site case is identical with the table map omitted.

Set $q=N-1$, $\mathfrak b=\mathfrak g_q$ and $\mathfrak a=\mathfrak l_N$. We have
\begin{equation}\label{eq:contain}
 \mathfrak a\subseteq\mathfrak b\otimes\mathfrak b,\qquad
 \mathfrak c=\operatorname{Lie}\langle\mathfrak a,\mathfrak b\otimes I,
                              I\otimes\mathfrak b\rangle\subseteq\mathfrak l_q .
\end{equation}
For the first inclusion take a two-site generator $\widehat X$ projecting to $X$. Insert an interior normalized $p'$ on the second site and condition there on a nonzero effect $f$, denoting the two operations by $J$ and $C$. At each width through $q$ the tuple
\[
            \left(\frac{C\exp(t\widehat X/l)J}{f(p')}\right)^l
\]
lies in the one-site cone for positive integers $l$. Its factor is identity at $t=0$. The limit as $l\to\infty$ is an exponential for either sign, so the projected generator $(I\otimes f)X(\cdot\otimes p')/f(p')$ lies in $\mathfrak b$. This uses only the isolated pair table after insertion. Vary the spanning rows and vectors and slice in both directions. Intersecting the two tensor subspaces gives the first inclusion. For the second inclusion first restrict the pair tuples from $N$ to $q$. A one-site tuple through $q$ can also be placed on either port of the pair through $q$, by using its prescribed action with the other port among the spectators. Conditioning on an effect there shows that the induced action on the pair table is the isolated one-site action tensored with identity. This proves kernel preservation, also for inverse tuples. The actual path is in the identity component of the two-site tuple group through $N$ by the inverse limits and \eqref{eq:aut}. Take an exponential word in that tuple group and then project. Thus each $B(s)$, including the flip, is an exponential word from $\mathfrak a$. Closedness of the projected group is not required.

\paragraph{Complex simple factors.}
Complexify and put $E=V_{\C}$. A proper nonzero $\mathfrak b_{\C}$-invariant subspace $U$ would make $U\otimes E$ invariant under the flip by \eqref{eq:contain}. This is impossible. Hence $\mathfrak b_{\C}$ is irreducible and its radical consists of scalars. Indeed a common weight of the radical exists by Lie's theorem. The connected group generated by $\mathfrak b_{\C}$ fixes that weight by finiteness of the weights, so its common eigenspace is the whole space. Write
\[
  \mathfrak b_{\C}=\C I\oplus\bigoplus_i\mathfrak s_i,\qquad
                    E=\bigotimes_i E_i
\]
with each simple ideal acting irreducibly and nontrivially on its factor.

Take a left and a right copy of this list of factors. Draw an edge when $\mathfrak a_{\C}$ has nonzero projection onto $\mathfrak s_i\otimes\mathfrak s_j$ on opposite sides. The entire mixed space then lies in $\mathfrak c_{\C}$. Indeed within $\mathfrak b_{\C}\otimes\mathfrak b_{\C}$ the mixed modules under both local adjoint actions are irreducible, mutually inequivalent and distinct from the scalar and local modules. Project the submodule generated by $\mathfrak a_{\C}$ using complete reducibility.

An edge gives all traceless matrices on the joined factors. For $X,X'\in\mathfrak s_i$ and $Y\in\mathfrak s_j$, the commutator of $X\otimes Y$ with $X'\otimes Y^a$ gives $[X,X']\otimes Y^{a+1}$. Thus we obtain $\mathfrak s_i$ times all positive powers on the right. These powers span the full matrix algebra. Polarization gives symmetrized words, and swapping adjacent letters changes a word by a shorter nonempty word with a bracket. Induction gives all nonempty words, a nonzero ideal in the full matrix algebra generated by irreducibility and Burnside's theorem. Apply the same argument in the opposite direction, using the traceless matrices now available on the second factor. This gives $\operatorname{End}(E_i)\otimes\mathfrak{sl}(E_j)$. Repeat the first direction with $\mathfrak{sl}(E_i)$ in place of $\mathfrak s_i$. The resulting spaces $\mathfrak{sl}(E_i)\otimes\operatorname{End}(E_j)$ and $\operatorname{End}(E_i)\otimes\mathfrak{sl}(E_j)$ span all traceless matrices on the pair.

Successively attach vertices along a spanning tree. The local traceless algebras of a joined block and a new vertex generate the whole mixed module from one nonzero mixed term. Conversely no generator couples different components. For each component, including any isolated vertex, let $D_\alpha$ be its tensor product and $\mathcal A_\alpha=\operatorname{End}(D_\alpha)\otimes I_{\mathrm{rest}}$. Each generator normalizes every $\mathcal A_\alpha$ under commutation since it is a sum of terms supported within components. Hence the exponential word for the flip preserves each $\mathcal A_\alpha$ by conjugation. But it carries the matrix algebra of any left vertex to that of its right copy. Distinct component algebras intersect only in scalars, so opposite copies belong to the same component. This excludes isolated vertices. We obtain
\[
       E\otimes E=\bigotimes_\alpha D_\alpha,\qquad
       \mathfrak c_{\C}=\C I\oplus
                         \bigoplus_\alpha\mathfrak{sl}(D_\alpha).
\]
In particular, whichever port is fresh, each simple pair block contains, as a subalgebra, a nonzero simple ideal of the local algebra of that port, and $\dim D_\alpha\ge4$.

\paragraph{Real structure and lifting.}
The pair table cone is closed, pointed and generating since its normalized base is compact, has mass one and spans. Exponentials of $\mathfrak c$ preserve this cone in both directions. Complex conjugation permutes the simple ideals above. If it fixed one, it would preserve the full associative matrix factor generated by that ideal. On this factor the involution is conjugation by an antilinear $J$ with $J^2=\pm I$ after scaling. Indeed after composing with entrywise conjugation one has an inner automorphism of a full complex matrix algebra, and $J^2$ is a real scalar since it is central and commutes with $J$. For the plus sign a real basis gives the compact rotation group on the factor. For the minus sign a basis of pairs $v,Jv$ gives the compact symplectic group. These connected groups are generated by exponentials of fixed traceless matrices and have no invariant vector on the factor. Averaging a real interior point in the pair table cone would give zero, impossible. Thus the factors occur in conjugate pairs. On two exchanged factors conjugation extends to a multiplicative antilinear isomorphism of their full matrix algebras. After entrywise conjugation it is inner in suitable identifications, so we may use conjugate defining bases, with no dual twist. On each such pair of dimension $d$ per factor the real Lie algebra is $\mathfrak{sl}_d(\C)$ viewed as real, acting on the two defining factors by $Z$ and $\bar Z$ in compatible bases.

The derived algebras of $\mathfrak c$ and $\mathfrak b$ are semisimple without compact simple summands. For $\mathfrak c$ this follows from the preceding paragraph. For $\mathfrak b$ a compact ideal would integrate to a compact action preserving the site cone. Averaging an interior point gives a nonzero fixed vector. The common kernel of the ideal is $\mathfrak b$-invariant, contrary to irreducibility and faithfulness.

Through $q$ each of these derived algebras lifts uniquely to the corresponding tuple Lie algebra. The same argument applies to any semisimple subalgebra of the image with no compact simple factors. In the inverse image choose a Levi subalgebra. The radical maps to zero, and the simple summands mapping nontrivially supply a section. It centralizes the compact kernel algebra. On the semisimple part this follows from innerness of derivations and the absence of maps from noncompact simple summands into compact algebras. On the center use discreteness of the automorphism group of the central torus of the connected kernel. The difference of two sections is therefore a homomorphism into the compact kernel algebra and vanishes. The same uniqueness on each local derived algebra shows that placing the one-site lifts agrees with restricting the pair lift. Disjoint lifts commute by interchange. Add the scalar generator as ordinary scalar multiplication. This proves the first input.

\paragraph{The independent span.}
Consider a conjugate pair of blocks of dimension $d$ and the lifted generator $\widehat D$ for $D=\operatorname{diag}(1,\ldots,1,1-d)$ acting on both. On the table its exponential grows at most as $e^{2t}$ for $t\ge0$. The mass identity gives the same bound up to a constant on the mass of every normalized input at each allowed width. Since positive vectors have norm bounded by a constant times mass, a normalized basis gives $\|\exp(t\widehat D_w)\|\le C_w e^{2t}$ on the full space. On an irreducible summand after complexification the highest weight therefore satisfies
\[
                \sum_{i=1}^{d-1} i(\alpha_i+\beta_i)\le2
\]
in Dynkin labels. Indeed the $i$th fundamental weight on $D$ is $i$ by the exterior power description. A highest weight vector grows with the exponential of the indicated sum times $t$.

Take $X=V_{w-1}\boxtimes V$ with the last site fresh. On $X\cong V_{w-1}\otimes V$ the two local generators for $Z$ in the derived site algebra act respectively as
\[
             \widehat Z_{w-1}\otimes I,\qquad I\otimes Z.
\]
This holds by independent insertion and interchange for the one-site tuples, then by differentiation and compatibility of the lifts. Thus $X$ is invariant under the local algebras before we know anything about invariance under the pair algebra.

Each simple ideal of the complexified derived algebra of the fresh site satisfies $\mathfrak s_i X_{\C}=X_{\C}$ in the sense of linear span, by independent insertion and the visible irreducible factor. Project $X_{\C}$ onto any irreducible summand of the lifted pair algebra along invariant summands. The projection intertwines that local ideal. If a simple pair ideal acts trivially on the summand, the local ideal it contains forces this projection to vanish. Indeed the projection kills the image of that ideal on $X_{\C}$, which spans $X_{\C}$. Thus in every contributing summand both weights above are nonzero in every conjugate pair. Each must be the first fundamental weight. This is precisely the visible type.

The sum of copies of that type is defined over $\R$ as it is canonical and the type has real form $V\otimes V$. Evaluation from this real module tensored with its intertwiner space gives the full sum by complexifying and using Schur's lemma. The two local derived algebras together act absolutely irreducibly on $V\otimes V$. Their invariant subspace $X$ consequently amounts to restricting just the multiplicity space. On $X$ the lifted word for $B(s)$ therefore acts as $B(s)$ on the visible pair times identity on the multiplicity space. This proves the second input.


\begin{thebibliography}{99}
\small\raggedright\setlength{\itemsep}{1.5pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{cdp} G. Chiribella, G.~M. D'Ariano and P. Perinotti, Probabilistic theories with purification, \emph{Phys. Rev. A} \textbf{81}, 062348 (2010). \href{https://arxiv.org/abs/0908.1583}{arXiv:0908.1583}.
\bibitem{nakahira} K. Nakahira, Two Operational Principles Single Out Quantum Theory, \href{https://arxiv.org/abs/2605.23217v2}{arXiv:2605.23217v2}.
\bibitem{qr01} Y. Li, \emph{Quantum Reconstruction from Ordinary Purification Convertibility}, \href{https://hexagonmath.org/2612.03314v1}{Hexagon 2612.03314v1} (2026). Also consulted in manuscript version 6, Section~2 and Theorem~1.
\bibitem{doubled} G. Chiribella and C.~M. Scandolo, Microcanonical thermodynamics in general physical theories, \emph{New J. Phys.} \textbf{19}, 123043 (2017). \href{https://arxiv.org/abs/1608.04460}{arXiv:1608.04460}.
\bibitem{bct} G.~M. D'Ariano, M. Erba and P. Perinotti, Classicality without local discriminability: decoupling entanglement and complementarity, \emph{Phys. Rev. A} \textbf{102}, 052216 (2020). \href{https://arxiv.org/abs/2008.04011v6}{arXiv:2008.04011v6}.
\bibitem{fermion40} G.~M. D'Ariano, F. Manessi, P. Perinotti and A. Tosini, Fermionic computation is non-local tomographic and violates monogamy of entanglement, \emph{EPL} \textbf{107}, 20009 (2014). \href{https://arxiv.org/abs/1307.7902}{arXiv:1307.7902}.
\bibitem{qr24} Y. Li, \emph{Quantum Reconstruction from a Short Exchange}, manuscript, version 2, 31 December 2026, Sections~3--4 and Proposition~11.
\bibitem{twirl} D. Centeno et al., Symmetry-induced failures of tomographic locality: constructing foil theories by twirling, \emph{Phys. Rev. A} \textbf{112}, L030202 (2025). \href{https://arxiv.org/abs/2407.21688}{arXiv:2407.21688}.
\bibitem{unified} Y. Li, \emph{Quantum Reconstruction from Operational Principles. Purification, Reversible Dynamics and Measurement Resources}, manuscript, version 107, 30 December 2026, Sections~68--69.
\bibitem{qr18} Y. Li, \emph{From Pairwise Decoding to Purification and Quantum Theory}, manuscript, version 2 (2026), Lemmas~2--3.
\bibitem{knapp40} A.~W. Knapp, \emph{Lie Groups Beyond an Introduction}, second edition, Progress in Mathematics 140, Birkh\"auser (2002).
\bibitem{fh15} W. Fulton and J. Harris, \emph{Representation Theory: A First Course}, Graduate Texts in Mathematics 129, Springer, New York (1991). \href{https://doi.org/10.1007/978-1-4612-0979-9}{doi:10.1007/978-1-4612-0979-9}.
\end{thebibliography}
\end{document}